\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.12in,textheight=9.15in,centering]{geometry}
\usepackage[hidelinks,pdftitle={Equally spaced zeros determine the sharp mesh in a four-point Laguerre inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\LL}{\mathcal L}
\newcommand{\mesh}{\operatorname{mesh}}
\newcommand{\grid}{G_{n,h}}
\title[Equally spaced zeros and the sharp mesh]{Equally spaced zeros determine the sharp mesh\\ in a four-point Laguerre inequality}
\author{Zijun Meng}
\date{27 December 2026}
\begin{document}
\begin{abstract}
Ireland asked whether equally spaced zeros give the sharp spacing
threshold at each degree in a four-point inequality of Br\"and\'en,
Krasikov and Shapiro. We prove that they do, for all admissible shifts.
At or above an explicit quadratic threshold it suffices to test one monic
polynomial of the prescribed degree at all real arguments.
The key step is that a strict failure on an arithmetic progression
persists when one more zero is added at the farther end with the
same spacing. We give exact formulas in degrees two and three and
formalize the reduction and the sharp thresholds in Lean.
\end{abstract}
\maketitle

\section{The fixed-degree question}

How far apart must the zeros of a real-rooted polynomial $p$ be for
\begin{equation}\label{eq:unit}
 p(x)^2+p(x-2)p(x+2)\le 2p(x-1)p(x+1)
 \qquad(x\in\R)
\end{equation}
to hold? Ireland \cite{ireland} proved that spacing $4$ suffices in every
degree and that no smaller uniform bound works. He found the exact
threshold $\sqrt{14}$ for quadratics and gave numerical estimates for
higher degrees. For cubics we obtain the sharp threshold
$\sqrt{7+\sqrt{219}/2}=3.79464415\ldots$.

For a nonzero real polynomial with all zeros real, let $\mesh(p)$ be
the least gap between consecutive zeros, counting multiplicities.
Write $P_x(s)=p(x-s)p(x+s)$. The general inequality is
\begin{equation}\label{eq:main}
 P_x(\lambda)+P_x(\lambda+u+v)
 \le P_x(\lambda+u)+P_x(\lambda+v).
\end{equation}
Here $\lambda\ge0$ and $u,v>0$. In the notation of
\cite[\S5, Conjecture 3]{bks} we have $u=\delta-\lambda$ and
$v=\gamma$. A zero increment gives equality, and in degree one the
inequality holds without a spacing condition. We assume $n\ge2$.

Put $T=\lambda+u+v$ and define
\[
 B=3(\lambda+T)^2+u^2+v^2,\qquad
 \grid(X)=\prod_{j=0}^{n-1}(X-jh).
\]
Call $h\ge0$ \emph{admissible in degree $n$} if \eqref{eq:main} holds
for all real $x$ and every such $p$ of degree $n$ with $\mesh(p)\ge h$.

\begin{theorem}\label{thm:main}
For every $n\ge2$ and $h\ge0$, the following conditions are equivalent.
\begin{enumerate}
\item[\rm(i)] $h$ is admissible in degree $n$.
\item[\rm(ii)] $h^2\ge B$ and \eqref{eq:main} holds for $\grid$ at every $x\in\R$.
\item[\rm(iii)] For every $s\ge h$, \eqref{eq:main} holds for $G_{n,s}$ at every $x\in\R$.
\end{enumerate}
The admissible spacings form a closed ray $[M_n,\infty)$.
\end{theorem}

For \eqref{eq:unit} condition (ii) says to check $h\ge\sqrt{14}$ and
then just the polynomial with zeros $0,h,\ldots,(n-1)h$.
Thus the equally spaced examples used for the lower bounds in
\cite[Table~1]{ireland} determine the sharp thresholds.

\newpage
Theorem~\ref{thm:main} answers the second question in
\cite[\S8]{ireland}. It characterizes $M_n$ as the least $h\ge\sqrt B$
passing a one-variable polynomial test. The first question there, concerning higher even derivatives of
$P_x$, is addressed separately in \cite{laif}.

Ireland's reduction \cite[Remark 3.3]{ireland} uses arithmetic
progressions in \emph{all} degrees up to $n$. This dependence on smaller
degrees arises because moving a single zero leads to a product with
that zero removed. We show that, once $h\ge\sqrt B$, the degree-$n$
test implies all the required lower-degree tests at the same spacing.
In particular, the method applies even below the degree-independent
bound $2(\lambda+T)$ of \cite[Theorem 1.2]{ireland}.

\section{Compression and extension}

By symmetry assume $u\le v$. Use the squared shifts
\[
 a=\lambda^2,\quad b=(\lambda+u)^2,\quad c=(\lambda+v)^2,\quad d=T^2,
 \qquad a<b\le c<d.
\]
Set $\ell=b-a$, $\rho=d-c$ and $D=\rho-\ell=2uv>0$.
For any function $f$ on these four points write
\[
 \LL f=f(b)+f(c)-f(a)-f(d).
\]
Factor $p(X)=C\prod_i(X-\xi_i)$ and write $r_i=\xi_i-x$ for the
signed positions of its zeros relative to the evaluation point. Then
\[
 P_x(s)=C^2 Q(s^2),\qquad Q(t)=\prod_i(r_i^2-t).
\]
Indeed $(x-s-\xi_i)(x+s-\xi_i)=r_i^2-s^2$. Thus \eqref{eq:main}
is equivalent to $\LL Q\ge0$. Translating all the $r_i$ by the same
amount simply changes the evaluation point.

\begin{lemma}[Root compression {\cite[\S3]{ireland}}]\label{lem:compression}
Let $h>0$. If $\LL Q\ge0$ on every arithmetic progression of spacing
$h$ and length at most $n$, then it holds for every configuration of at
most $n$ roots with gaps at least $h$.
\end{lemma}

\begin{proof}
Induct on the number of roots, starting with $\LL 1=0$.
If we move one root from $r$ to $r'$ with $|r'|\le |r|$ and keep all
gaps at least $h$, the old value minus the new value is
\[
 (r^2-(r')^2)\LL\!\left(\prod_{i:\,r_i\ne r}(r_i^2-t)\right)\ge0
\]
by induction. On each side of zero list the distances in increasing
order, assigning a root at zero to just one side. Choose $z,y\ge0$
with $z+y=h$ so the first distances are at least $z$ on the left and
$y$ on the right. This is possible because the two first distances
sum to at least $h$, with no constraint from an empty side.
Move the left distances in order to $z,z+h,\ldots$ and the right
distances to $y,y+h,\ldots$. Each move respects the gaps and can only
decrease the functional. The resulting roots form the required progression.
\end{proof}

To pass between degrees, define
\[
 H(f)=\ell f(a)-\rho f(d)+(c-b)\big(f(a)-f(b)\big).
\]
A direct calculation gives
\begin{equation}\label{eq:extension}
 \LL\big((r^2-t)f(t)\big)=(r^2-c)\LL f-H(f).
\end{equation}
Thus a failure of the inequality survives the addition of a root at
distance greater than $T$ whenever $H(f)\ge0$.

\begin{lemma}[Persistence of a failure]\label{lem:fail}
Suppose $h\ge\sqrt B$ and the $r_i$ form a nonempty arithmetic progression
of spacing $h$. If $\LL Q<0$, then $H(Q)\ge0$. Consequently adjoining
one root at the farther end of the progression gives another strict failure.
\end{lemma}

\newpage
\begin{proof}[Proof of Lemma~\ref{lem:fail}]
We have $h>\lambda+T$. An additional root one step beyond the
endpoint farther from zero has distance at least $h$, so the last
assertion follows from \eqref{eq:extension}. For the first, we prove
\begin{equation}\label{eq:both}
 Q(b)\le Q(a),\qquad \rho Q(d)\le \ell Q(a).
\end{equation}
We distinguish the number of roots at distance less than $T$.

\smallskip\noindent
\emph{No such root.}
If $f$ is a product of factors $r^2-t$ with $|r|\ge T$, it is nonnegative
and nonincreasing on $[a,d]$. It satisfies
\begin{equation}\label{eq:cross}
 \rho\big(f(a)-f(b)\big) f(d)
 \le \ell\big(f(c)-f(d)\big)f(a).
\end{equation}
This holds for a single factor since $f(d)\le f(a)$.
To check closure under products, write $U_f=f(a)-f(b)$ and
$V_f=f(c)-f(d)$. For two such functions,
\[
 U_{fg}\le U_f g(a)+U_g f(a),\qquad
 V_{fg}\ge V_f g(d)+V_g f(d).
\]
Multiply the bounds \eqref{eq:cross} for $f,g$ by $g(a)g(d),f(a)f(d)$
respectively and add. This proves \eqref{eq:cross} for $fg$.
Since $\LL Q=V_Q-U_Q<0$, we have $U_Q>V_Q\ge0$. Apply
\eqref{eq:cross} and divide by $U_Q$ to get \eqref{eq:both}.

\smallskip\noindent
\emph{One such root.}
Let its distance be $z$ and write $Q(t)=(z^2-t)S(t)$. If $z\ge\lambda$,
then $Q(a)\ge0\ge Q(d)$ and $Q(b)\le Q(a)$ since $S$ is nonnegative
and nonincreasing. Suppose $z<\lambda$. Every remaining distance on
either side is bounded below by $jh-\lambda$ for the $j$th remaining
root on that side, $j\ge1$. We claim
\begin{equation}\label{eq:sep}
 h(h-2\lambda)\ge\tfrac72 d.
\end{equation}
Indeed $B=4(\lambda^2+\lambda T+T^2)-2uv\le4(\lambda+T)^2$ and
$u^2+v^2\ge(T-\lambda)^2/2$. As $h\ge\sqrt B>\lambda$,
\[
 h(h-2\lambda)\ge B-2\lambda\sqrt B
 \ge\tfrac72 T^2+\lambda T-\tfrac12\lambda^2\ge\tfrac72 d.
\]
The corresponding factor at $a$ is at least
$(jh-\lambda)^2-a\ge j^2h(h-2\lambda)$.
On either side the sum of $1/j^2$ is at most $7/4$, by keeping the
first two terms and using $1/j^2\le 1/(j-1)-1/j$ thereafter.
Thus $\sum_{i:\,|r_i|\ne z}(r_i^2-a)^{-1}\le1/d$.

For $a\le t\le d$, multiplying the factors
$1-(t-a)/(r_i^2-a)$ of $S(t)/S(a)$ gives
$0\le S(a)-S(t)\le(t-a)S(a)/d$. Hence
\[
 Q(a)-Q(t)=(t-a)S(a)-(t-z^2)\big(S(a)-S(t)\big)\ge0.
\]
Taking $t=b,d$ proves \eqref{eq:both}, since $Q(a)<0$ and $\rho>\ell$.

\smallskip\noindent
\emph{Two such roots.}
There cannot be more since $h>T$. The two have opposite signs.
For either distance $z$ we have $z\ge h-T$ and
\[
 2(d-z^2)\le 2\big(d-(h-T)^2\big)\le 4d-h^2\le 2uv.
\]
In particular $z^2\ge d-uv>c$ and $z^2-a\ge u^2+uv+v^2$.
It follows that $Q(b)\le Q(a)$, and for each of these two factors
\[
 \frac{d-z^2}{z^2-a}\le\frac{uv}{u^2+uv+v^2}\le\frac13,\qquad
 \frac{\rho}{\ell}\,\frac{d-z^2}{z^2-a}
 \le\frac{uv+2v^2}{u^2+uv+v^2}\le 3.
\]
Here $\rho/\ell=1+2v/(2\lambda+u)\le1+2v/u$.
Use the first bound for one factor and the second for the other.
The remaining factors are nonnegative and nonincreasing, proving
$\rho Q(d)\le\ell Q(a)$. This finishes \eqref{eq:both} and the proof.
\end{proof}

\newpage
\section{The threshold and the cubic formula}

For two roots $r,s$ a direct expansion gives
\begin{equation}\label{eq:quad}
 \LL\big((r^2-t)(s^2-t)\big)=uv\big((r-s)^2+(r+s)^2-B\big).
\end{equation}
It follows that $M_2=\sqrt B$, with equality at the centered pair.
For the cubic define
\[
 R=B/2,\qquad W=\lambda+T,\qquad
 E=\tfrac14\big(3W^2(W^2-u^2-v^2)-u^2v^2\big).
\]
Here $E>0$ since $W\ge u+v$. The grid $z-h,z,z+h$ gives
\begin{align}
 Q(t)&=(z^2-t)\big((z^2+h^2-t)^2-4h^2z^2\big),\notag\\
 \LL Q&=2uv\left[3\left(z^2-\frac R2\right)^2
             +(h^2-R)^2-(R^2+E)\right].\label{eq:cubic}
\end{align}
In particular the spacing $h=\sqrt B$ fails in degree three at $z=h/2$.

\begin{proof}[Proof of Theorem~\ref{thm:main}, equivalence]
Condition (i) implies (iii). If $h<\sqrt B$ and $n=2$, the centered pair
of spacing $h$ fails by \eqref{eq:quad}. If $h<\sqrt B$ and $n\ge3$, take
the cubic failure at spacing $\sqrt B$ and apply Lemma~\ref{lem:fail}
until the degree is $n$. Thus (iii) forces $h\ge\sqrt B$ and implies (ii).

Assume (ii). Any failed progression of length less than $n$ and spacing
$h$ would extend, by Lemma~\ref{lem:fail}, to a failed progression of
length $n$ at the same spacing. Every translate of such a progression
is tested by varying $x$ in (ii). Hence all shorter progressions pass.
Lemma~\ref{lem:compression} now gives (i).
\end{proof}

\begin{corollary}\label{cor:cubic}
The sharp cubic threshold satisfies
$M_3^2=R+\sqrt{R^2+E}$. In \eqref{eq:unit} this gives
$M_2=\sqrt{14}$ and $M_3=\sqrt{7+\sqrt{219}/2}$.
\end{corollary}
\begin{proof}
Minimize \eqref{eq:cubic} at $z^2=R/2$ and use $h^2\ge B=2R$ in (ii).
For $(\lambda,u,v)=(0,1,1)$ one has $R=7$ and $E=23/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, attainment]
Admissibility is monotone in $h$. Condition (ii) defines a closed set,
because for each fixed $x$ the test is a polynomial inequality in $h$.
Nonemptiness also follows from \cite[Theorem 1.2]{ireland}. We include
an elementary argument so the proof can be checked independently.

Choose $\varepsilon>0$ with $n\varepsilon d\le D$ and take $K>T$
with $d\le\varepsilon(K^2-d)$. Call a root \emph{far} if its distance
from zero is at least $K$. For a product $f$ of at most $n$ far factors,
\[
 0\le f(a)-f(d)\le n\varepsilon f(a).
\]
Indeed each factor, divided by its value at $a$, decreases by
$(d-a)/(r_i^2-a)\le\varepsilon$. If $\LL f\ge0$, we have
$0\le\LL f\le f(a)-f(d)$ since $f(b),f(c)\le f(a)$. For any real $z$,
\begin{align*}
 \LL\big((z^2-t)f\big)
 &=(z^2-a)\LL f+(d-a)f(d)-(b-a)f(b)-(c-a)f(c)\\
 &\ge D f(a)-d\big(f(a)-f(d)\big)\ge0.
\end{align*}
Here $(z^2-a)\LL f\ge-a(f(a)-f(d))$. Starting with $f=1$,
add all far factors first. With spacing at least $2K$, there is at
most one other factor, which we add last. Thus $2K$ is admissible.
\end{proof}

\newpage
\section{The unit shifts and Ireland's table}

For \eqref{eq:unit}, Table~1 of \cite{ireland} gives numerical lower
bounds from equally spaced roots. Theorem~\ref{thm:main} proves
that the corresponding exact thresholds are sharp for unrestricted
configurations. We also checked the rounded values separately by
integer arithmetic. Table~\ref{tab:mesh} reports intervals of width
$10^{-8}$.

\begin{table}[h]
\centering\small
\caption{Enclosures $k/10^8<M_n\le(k+1)/10^8$ for \eqref{eq:unit}.
The last two columns are used in the check described below.}\label{tab:mesh}
\begin{tabular}{r@{\qquad}r@{\qquad}c@{\qquad}r@{\qquad}r}
\hline
$n$ & $k$ & Ireland's value & Witness $y$ & Nodes\\ \hline
  2 & 374165738 & 3.7417 & 0 & 1\\
  3 & 379464415 & 3.7946 & $8077/8307$ & 33\\
  4 & 385342558 & 3.8534 & 0 & 9\\
  5 & 387589686 & 3.8759 & $2035/2061$ & 35\\
 10 & 393799328 & 3.9380 & 0 & 19\\
 20 & 396854846 & 3.9685 & 0 & 35\\
 50 & 398732489 & 3.9873 & 0 & 67\\
100 & 399364783 & 3.9936 & 0 & 101\\ \hline
\end{tabular}
\end{table}

For $h=p/q>0$ use the centered grid with roots $jh/2$,
$j\in J=\{1-n,3-n,\ldots,n-1\}$. Define
\[
 A_i(X)=\prod_{j\in J}\big(p^2(X-j)^2-4i^2q^2\big),\qquad
 C(X^2)=2A_1(X)-A_0(X)-A_2(X).
\]
The right side is even. With $X=2x/h$ it is the required difference
multiplied by $(4q^2)^n$. We therefore test $C(y)\ge0$ for $y\ge0$.

At the lower endpoint in each row of Table~\ref{tab:mesh}, substituting
the indicated rational $y$ gives $C(y)<0$. At the upper endpoint we
verify strict positivity as follows. Write $C(y)=\sum_{i=0}^m c_i y^i$,
where $m=n-1$, and compactify the half-line by $y=t/(1-t)$. The polynomial
\[
 (1-t)^m C\big(t/(1-t)\big)
   =\sum_{i=0}^m c_i t^i(1-t)^{m-i}
\]
has Bernstein coefficients $c_i/\binom mi$ on $[0,1]$. If they are all
positive, so is the polynomial since the Bernstein basis is nonnegative
and sums to one.

For reproducibility, the following subdivision uses integers throughout.
Start with $v_i=c_i\,i!(m-i)!$. If all entries are positive, accept
the interval. Otherwise form rows by
\[
 v_i^{(0)}=v_i,\qquad
 v_i^{(r+1)}=v_i^{(r)}+v_{i+1}^{(r)}\quad(0\le i<m-r).
\]
For $0\le r\le m$, the two new vectors have entries
\[
 L_r=2^{m-r}v_0^{(r)},\qquad
 R_{m-r}=2^{m-r}v_{m-r}^{(r)}.
\]
These are the Bernstein coefficients on the left and right halves,
respectively, up to a common positive scale. This is midpoint subdivision,
as is also seen by substituting $t/2$ and $(1+t)/2$ in the displayed
polynomial and expanding. Apply the same test to each half.
The node count includes the original interval and every interval visited.
All leaves pass. Since the upper endpoints also satisfy $h^2\ge14$,
Theorem~\ref{thm:main}(ii) gives the claimed upper bounds.

\newpage
\section*{Reproducing the numerical checks}
\small
For a row of Table~\ref{tab:mesh}, run \texttt{check(n,k,r,s)} with $r/s$
the listed witness. For $y=0$, run \texttt{check(n,k)}. The assertion
checks the lower endpoint after clearing denominators. The return value
is the upper-endpoint node count. For example,
\texttt{check(3,379464415,8077,8307)} returns $33$.
{\fontsize{8.4}{9.5}\selectfont
\begin{verbatim}
from math import factorial

def coeffs(n, p):
    def A(i):
        v = [1]
        for j in range(1-n, n, 2):
            w = [0]*(len(v)+2)
            for r, t in enumerate(v):
                w[r]   += t*((p*j)**2 - (2*i*10**8)**2)
                w[r+1] -= 2*t*j*p*p
                w[r+2] += t*p*p
            v = w
        return v
    return [2*b-a-c for a,b,c in zip(A(0),A(1),A(2))][:-1:2]

def nodes(v):
    if min(v) > 0:
        return 1
    if min(v[0], v[-1]) <= 0:
        raise ValueError("nonpositive endpoint")
    L, R = [], []
    while v:
        L.append(v[0] << (len(v)-1))
        R.append(v[-1] << (len(v)-1))
        v = [x+y for x,y in zip(v, v[1:])]
    return 1 + nodes(L) + nodes(R[::-1])

def check(n, k, r=0, s=1):
    c = coeffs(n, k)
    assert sum(x*r**i*s**(n-1-i) for i,x in enumerate(c)) < 0
    c = coeffs(n, k+1)
    return nodes([x*factorial(i)*factorial(n-1-i) for i,x in enumerate(c)])
\end{verbatim}
}

\section*{Formal verification and AI use}
The file \texttt{MeshTest.lean} uses Lean 4.34.1 and Mathlib. It represents
a real-rooted polynomial by its nonzero leading coefficient and an ordered
list of real zeros, allowing repetitions. In namespace
\texttt{MeshTest.Steps}, the theorems \texttt{fixed\_degree} and
\texttt{same\_threshold} give the equivalences of Theorem~\ref{thm:main}.
The theorems \texttt{minimum} and \texttt{sharp\_threshold} prove attainment
and optimality. The cubic formula is \texttt{cubic\_threshold}, with
specialization \texttt{unit\_cubic}. These results depend only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The numerical enclosures in Table~\ref{tab:mesh} were checked separately
in Python. No Lean proof calls the numerical checker.

GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.


\begin{thebibliography}{3}
\raggedright
\bibitem{bks}
P. Br\"and\'en, I. Krasikov and B. Shapiro,
\emph{Elements of P\'olya--Schur theory in finite difference setting},
\href{https://arxiv.org/abs/1204.2963v1}{arXiv:1204.2963v1} (2012).

\bibitem{ireland}
D. Ireland, \emph{An inequality for polynomials with separated real zeros},
\href{https://hexagonmath.org/2612.07625v1}{Hexagon 2612.07625v1} (2026).

\bibitem{laif}
GitHub user \texttt{ssenge},
\emph{Laguerre inequalities of all orders away from the diagonal},
\href{https://github.com/ssenge/LAIF/blob/c859e33bb6ed72d7964416de38be54288ce973ea/laif/laguerre-off-diagonal/README.md}{LAIF, research note}
(27 December 2026).
\end{thebibliography}
\end{document}